\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\TT}{\mathbb T_L}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dk}{d_{\mathrm K}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\title{Facet fluctuations of random polytopes in cylinders with smooth bases}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $F_n$ count the facets of the hull of $n$ independent uniform
points in $D\times[0,1]$, where the planar convex body $D$ has $C^3$
boundary and positive curvature. Its mean and variance are asymptotic
to positive universal multiples of the affine perimeter of $D$ times
$(n/|D|)^{1/3}$. We identify the variance constant by an absolutely
convergent Poisson covariance integral and prove a Kolmogorov bound
of order $n^{-1/15}$ for normal approximation. The proof controls
wide empty caps by resampling points near the ends of the cylinder.
\end{abstract}


\section{Introduction}

A supporting plane of a random hull in a cylinder can cut off a cap
of small volume even when the cap projects onto the entire base.
Such planes lie close to an end face and can induce dependence over
long distances. We quantify this dependence by relating the tangential
width of a cap to its axial extent.

Let $D\subset\R^2$ be a convex body of area $|D|$ with $C^3$ boundary
and curvature $\kappa(s)>0$ in arclength $s$. For $n\ge4$ let $F_n$
count facets of the hull $P_n$ of $n$ independent uniform points in
$K=D\times[0,1]$. Put
\[
 T=(n/|D|)^{1/3},\qquad L=T\int_{\partial D}\kappa(s)^{1/3}\dd s .
\]
Write $Y^\circ=Y-\E Y$, $\|Y\|_p=(\E|Y|^p)^{1/p}$ and
$\dk(Y,\Phi)=\sup_x|\Prob(Y\le x)-\Phi(x)|$ for the standard normal
distribution function $\Phi$.

Consider a unit intensity Poisson process on
\[
 E=\{(u,v,z):v\ge u^2/2,\ 0\le z\le1\}.
\]
Let $X(I)$ count unordered triples with plane $v=au+b+cz$, $a\in I$,
having no process point strictly below that plane. Set $U(t)=X([t,t+1))$
and define
\begin{equation}\label{constants}
 m=\E U(0),\qquad
 \sigma^2=\int_{\R}\Cov(U(0),U(t))\dd t .
\end{equation}

\begin{theorem}\label{main}
The integral in \eqref{constants} converges absolutely and
$m,\sigma^2\in(0,\infty)$. For every such $D$,
\[
 \E F_n\sim mL,\qquad
 \Var F_n\sim \sigma^2 n^{1/3}|D|^{-1/3}
                    \int_{\partial D}\kappa(s)^{1/3}\dd s .
\]
For all sufficiently large $n$,
$\dk(F_n^\circ/\sqrt{\Var F_n},\Phi)\le C_D n^{-1/15}$.
\end{theorem}

For a disc, $L=2\pi^{2/3}n^{1/3}$ independently of the radius.
Affine invariance of face counts gives the same laws for elliptical
bases and arbitrary positive heights. The large-$n$ qualification
allows for $F_4=4$ almost surely.

\begin{corollary}
The vertex and edge counts have variances asymptotic to
$\sigma^2 L/4$ and $9\sigma^2 L/4$, respectively, and satisfy the
same normal approximation bound after standardisation.
\end{corollary}
\begin{proof}
Almost surely $P_n$ is simplicial. Edge--facet incidence counting
and Euler's formula give $f_1=3F_n/2$ and $f_0=2+F_n/2$.
\end{proof}

\paragraph{Background.}
Dwyer \cite{dwyer} bounded expectations for products of balls.
Besau, Gusakova and Th\"ale \cite[Theorem~1.1]{besau} obtained order
$n^{1/3}$ for $\E F_n$ in a circular cylinder. Theorem~\ref{main}
answers their Open Problems 5.3 and 5.6 on the mean constant and
fluctuations in this uniform three-dimensional cylinder case.
The wet-part lower bound of B\'ar\'any and Reitzner
\cite[Theorem~1.3]{barany-reitzner} already yields $\Var F_n\ge c_D n^{1/3}$.
Indeed, vertical cuts of volume fraction at most $1/n$ cover a strip
of width $c_D n^{-2/3}$ along the lateral boundary by the planar
cap estimate below. The variance asymptotics of Calka and Yukich
\cite{calka-yukich} assume positive Gaussian curvature, which vanishes
on this surface. Th\"ale \cite{thale} proves uniform Berry--Esseen
bounds for planar random polygons. Here even the limiting process
retains the full axial interval.

We first bound the variance contributed by each dyadic width.
For the variance limit we keep a fixed width cutoff while passing
to the parabolic cylinder. For normal approximation we instead let
the cutoff grow, balancing the omitted variance against the number
of arcs available for a dependency graph estimate.

\section{Cap geometry and localisation}

Take a Poisson sample of intensity $T^3$ on $K$, allowing real $n>0$.
Let $G_n$ count unordered triples once per empty open side. This
counts facets for sizes at least four, gives two for size three and
zero below. Almost surely there are no horizontal triples, coplanar
quadruples or collinear triple projections onto any fixed coordinate
plane, by absolute continuity, also on $E$ by exhaustion.

We use Poisson tuple integration throughout. To average a non-negative
sum over ordered distinct $k$-tuples, integrate the inserted tuple
against the product intensity and use an independent process for the
remaining points. For finite mass $M$, condition on size $j$ and
use the normalised intensity for each point. The $(j)_k=j!/(j-k)!$
choices cancel the corresponding factors in $e^{-M}M^j/j!$.
For infinite mass restrict tuples to bounded sets, condition on the
exterior and exhaust the space. Thus an open cap of intensity mass
$q$ through a given triple costs a factor $e^{-q}$ for emptiness.

\subsection{Centres and widths}

Let $\gamma(s)$ parametrise $\partial D$ by arclength with tangent
$\tau$ and inward unit normal $\eta$. Use the circle $\TT=\R/L\mathbb Z$
with coordinate $x(s)=T\int_0^s\kappa(t)^{1/3}\dd t$ modulo $L$.
Each open side through a triple cuts out a cap
\[
 d_s(y):=\eta(s)\cdot(y-\gamma(s))<h-\beta z_e,
 \qquad \beta\ge0,\quad z_e\in\{z,1-z\}.
\]
Normalise the planar gradient to unit length and take its unique
support point of minimum on $D$. This specifies the centre $x(s)$.
Measure $z_e$ from the end of greater depth, choosing $z$ in a tie.
Interior defining points imply $h>0$. The closed cap lies in
$z_e\le\ell=\min(1,h/\beta)$, with positive numbers divided by zero
interpreted as infinity.

For $0<h\le h_0$ with $h_0$ sufficiently small, the planar cap
$d_s\le h$ has area comparable to $h^{3/2}$ and lies within
$C\sqrt h$ of $\gamma(s)$. Indeed the local boundary graph in tangent
coordinate $t$ is $\kappa(s)t^2/2+O(|t|^3)$, uniformly between
positive quadratics. Integrate up to depth $h$, using strict convexity
and compactness to exclude points outside the chart.
Put $\rho=T\kappa(s)^{-1/6}\sqrt h$ for these caps and call the
others deep. Then
\begin{equation}\label{mass}
 q\asymp
 \begin{cases}
 \rho^3\ell & (h\le h_0),\\
 T^3\ell & (h>h_0).
 \end{cases}
\end{equation}
Use the maximal section for the upper bound. Up to $\ell/2$ the
depth is at least $h/2$, hence at least $h_0/2$ for deep caps.
Constants for $K$ may depend on $D$ and are uniform for large $n$.

On $E$ put $w=v-u^2/2$. Completing the square gives centre $a$,
$H=b+a^2/2+\max(c,0)>0$, $\rho=\sqrt H$ and $\ell=\min(1,H/|c|)$.
The lower cap satisfies
\[
 w<H-(u-a)^2/2-|c|z_e,\qquad
 q=\frac{4\sqrt2}3\int_0^1(H-|c|t)_+^{3/2}\dd t\asymp\rho^3\ell ,
\]
where $z_e=1-z$ if $c>0$ and $z_e=z$ otherwise. Translation of $u$
at fixed $w,z$ preserves volume, shifts centres equally and preserves
$H,c$. Thus counts on $E$ restricted by width and axial extent are
jointly stationary.

\subsection{Determining regions}

Except for deep caps, assign the least dyadic $r\in\{1,2,4,\ldots\}$
with $\rho\le r$. Write $Y_r(I)$ for the count of empty caps of
index $r$ centred in a half-open interval $I$, using the respective
triple conventions on $K$ and $E$. Use shorter arc distance on $\TT$.

\begin{lemma}\label{local}
For $|I|\le r$ all closed caps of indices at most $r$ centred in $I$
lie in a common deterministic rectangle times $[0,1]$, of planar
area at most $Cr^3/T^3$ on $K$ or $Cr^3$ in $(u,w)$ on $E$.
Families of counts at these indices on intervals separated between
families by more than $Cr$ are independent.
\end{lemma}
\begin{proof}
On $E$ use $|u-a|\le\sqrt2 r$ and $w\le r^2$. On $K$ the support
points travel arclength $O(r/T)$ and hence move by $O(r/T)$
tangentially and $O((r/T)^2)$ normally in the initial frame.
The normal rotates by $O(r/T)$. A point within $O(r/T)$ of its
support point at depth $O((r/T)^2)$ thus obeys the same bounds
in the initial frame. This proves the rectangle assertion.

The regions contain every possible defining triple and every point
that could violate emptiness. For longer intervals take unions after
subdivision. On $K$ all occurring indices satisfy $r\le C_D T$, so
the rectangles have diameter $O(r/T)$ for such indices. Chord length
is comparable to shorter arclength by unit speed near the diagonal
and compactness and simplicity elsewhere. Thus the stated separation
makes determining regions disjoint in either model. Use independence
of Poisson restrictions.
\end{proof}

\section{Moment bounds}

\begin{lemma}\label{mom}
For $|I|\le r$ and $1\le p<\infty$, $\|Y_r(I)\|_p\le C_p$.
The same holds for the entire deep count. Restricting either count
to $q\ge Q\ge1$ gives the bound $C_p e^{-c_p Q}$.
\end{lemma}
\begin{proof}
For $b\ge1$ all closed caps in the given class with $q\le b$ lie in
a deterministic region of mass $O(b)$. For $r>1$ we have $\rho>r/2$,
so intersect the rectangle of Lemma~\ref{local} times $[0,1]$ with
the two end layers of thickness $\min(1,Cb/r^3)$. Use full height
for $r=1$. For deep caps use all of $D$ and layers of thickness
$\min(1,Cb/T^3)$ by \eqref{mass}.

Let $Z_j$ count the empty caps with $j\le q<j+1$ in this class.
Tuple integration over the region for $b=j+1$ gives
$\E Z_j\le C(j+1)^3e^{-j}$. Also $Z_j\le2N_j^3$ for the Poisson
count $N_j$ there. Expanding an integer moment of order at least
$6p$ in factorial moments gives $\|Z_j\|_{2p}\le C_p(j+1)^3$.
Sum $\|Z_j\|_p\le\|Z_j\|_{2p}\Prob(Z_j>0)^{1/(2p)}$ from zero
or $\lfloor Q\rfloor$.
\end{proof}

\begin{lemma}\label{long}
For $B=|I|$ in either model,
\begin{equation}\label{arcs}
 \E Y_r(I)\le C(1+B/r),\qquad
 \|Y_r(I)^\circ\|_p\le C_p\sqrt{1+B/r}\quad(p=2,4,6).
\end{equation}
\end{lemma}
\begin{proof}
For $B>0$ split into $k=\lceil B/r\rceil$ pieces of length $r$
except possibly the last. Means add. Join pieces within $Cr$,
including across the circular seam. By Lemma~\ref{local} this is a
dependency graph of bounded degree, so disjoint vertex sets without
edges between them index independent families.

Expand the centred $p$th moment. Join positions of a term indexed by
equal or adjacent pieces. Isolated positions give zero by independence.
Otherwise there are at most $p/2$ components, giving $O_p(k^{p/2})$
terms. Indeed, for each possible spanning forest choose a root piece
per component and follow the forest with bounded choices per child.
H\"older's inequality and Lemma~\ref{mom} bound each term.
\end{proof}

For dyadic $1\le R\le L$ let $G_{n,R}=\sum_{r\le R}Y_r(\TT)$,
omitting deep caps. All width sums are dyadic. Since $r\le C_D L$
for occurring indices, geometric summation of \eqref{arcs} and
Lemma~\ref{mom} for deep caps give
\begin{align}
 \E G_n&\le CL, & \|G_n^\circ\|_2&\le C\sqrt L,\label{total}\\
 \E(G_n-G_{n,R})&\le CL/R, &
 \|(G_n-G_{n,R})^\circ\|_2&\le C\sqrt{L/R}.\label{tail}
\end{align}
For example, the centred tail bound uses the triangle inequality
and $\sum_{R<r\le C_D L}\sqrt{1+L/r}\le C_D\sqrt{L/R}$.

\section{The Poisson covariance integral}

Work on $E$. By stationarity and additivity, $\E Y_r(I)$ is
proportional to $|I|$ (first subdivide length $r$ equally, then use
monotonicity). Thus $\E Y_r(I)\le C|I|/r$ by Lemma~\ref{mom}.
For $U_r(t)=Y_r([t,t+1))$ we obtain
\[
 \|U_r(t)\|_p\le\|U_r(t)\|_{2p}\Prob(U_r(t)>0)^{1/(2p)}
 \le C_p r^{-1/(2p)} .
\]
Hence $U=\sum_r U_r$ in every finite $L^p$, with local finiteness
almost surely by considering integer windows. Also $m>0$ by tuple
integration over small perturbations of three points on $v=u/2+1$
with non-collinear $(u,z)$ projections near $(0,1/2)$. These triples
have slopes in $(0,1)$ and finite cap volumes.

\begin{proposition}\label{abs}
$\displaystyle\sum_{r,s}\int_{\R}|\Cov(U_r(0),U_s(t))|\dd t<\infty$.
\end{proposition}
\begin{proof}
By stationarity take $r\le s$. Only $J=[-Cs,Cs]$ matters by
Lemma~\ref{local}. For any $a<b$,
$\int_a^b U_r(x)\dd x\le Y_r([a,b+1))$, since each centre contributes
at most one.

Suppose $r\ge\sqrt s$. The product of means integrates over $J$ to
$O(1/r)$. Translate the second window to $y$, putting the first at
$y-t$, and average over $0\le y\le s$. Then
\[
 \int_J\E[U_r(0)U_s(t)]\dd t
 \le\frac1s\E\left[\int_0^s U_s(y)\dd y
             \int_{-Cs}^{(C+1)s}U_r(x)\dd x\right]\le C'/r .
\]
Indeed, the two integrals have $L^2$ norms $O(1)$ and $O(s/r)$
by the sliding window bound and \eqref{arcs}.

For $r<\sqrt s$ retain only $\ell\le s^{-2}$ in $U_s$, giving $V_s$.
Discarded caps have $q\ge cs$ since $\rho>s/2$. By Lemma~\ref{mom}
and Cauchy--Schwarz their absolute covariance integrates over $J$ to
at most $Cs e^{-c's}$. The entire process $V_s$ is determined by the
two layers $\min(z,1-z)\le s^{-2}$. Replace these layers once by
independent Poisson points when computing $U_r(0)$. The resulting
$U'_r$ has the same law and is independent of all $V_s(t)$.
A change requires a point of either copy in the layers within the
determining region, of volume at most $Cr^3s^{-2}$. Fourth moments give
\[
 \|U_r(0)-U'_r\|_2\le C(r^3s^{-2})^{1/4}\le Cs^{-1/8}.
\]
Subtracting $U'_r$ in the joint expectation gives
\[
 \int_J|\Cov(U_r(0),V_s(t))|\dd t
 \le\E\left[|U_r(0)-U'_r|\int_J V_s(t)\dd t\right]\le Cs^{-1/8},
\]
since the sliding integral has bounded $L^2$ norm by \eqref{arcs}.
Both bounds sum over dyadic $s$ even with $O(1+\log s)$ choices of $r$.
\end{proof}

Put $U_{\le R}=\sum_{r\le R}U_r$. By $L^2$ convergence and
Proposition~\ref{abs}, \eqref{constants} converges absolutely and
\begin{equation}\label{cut}
 v_R:=\int_{\R}\Cov(U_{\le R}(0),U_{\le R}(t))\dd t\longrightarrow\sigma^2.
\end{equation}
By stationarity and Fubini's theorem,
\[
 B^{-1}\Var\left(\int_0^B U(t)\dd t\right)
 =\int_{\R}(1-|t|/B)_+\Cov(U(0),U(t))\dd t\longrightarrow\sigma^2.
\]
For $B\ge1$ the sliding integral differs from $X([0,B))$ by at most
$U(0)+U(B)$, uniformly bounded in $L^2$. The triangle inequality
for centred norms therefore gives $\Var X([0,B))/B\to\sigma^2$.

\begin{proposition}\label{pos}
The constant $\sigma^2$ is strictly positive.
\end{proposition}
\begin{proof}
At intensity $\lambda>0$, scaling $(u,v)$ by
$(\lambda^{1/3},\lambda^{2/3})$ gives unit intensity and scales centres
by $\lambda^{1/3}$. Thus the unit window mean is
\[
 m\lambda^{1/3}=\frac16\int_{0\le a<1}\lambda^3 e^{-\lambda q}\dd\mathbf p ,
\]
where $\mathbf p$ ranges over ordered triples in $E^3$ with Lebesgue
measure and $q$ is the volume of their open lower cap $C_{\mathbf p}$.
Near one the derivative is dominated by $Ce^{-q/2}$, integrable by
this identity at $\lambda=1/2$. Hence
\[
 \frac16\int_{0\le a<1}(3-q)e^{-q}\dd\mathbf p=m/3 .
\]

Let $N$ count unit intensity points in $S=\{0\le u<B,\ w\le J\}\cap E$.
Tuple integration gives
\[
 \Cov(X([0,B)),N)=\frac16\int_{0\le a<B}e^{-q}
 \left(\sum_{i=1}^3\mathbf1_S(p_i)-|C_{\mathbf p}\cap S|\right)\dd\mathbf p .
\]
The inserted points contribute the indicators and conditioning on
emptiness removes the expected count in the intersection.

Divide by integer $B$ and translate each centre interval $[j,j+1)$
back to $[0,1)$ at fixed $w,z$. For a fixed triple and cap the
bounded horizontal range lies in $[-j,B-j)$ for all but $O_{\mathbf p}(1)$
of the $B$ translates. By domination by $(3+q)e^{-q}$, at fixed $J$
the covariance divided by $B$ tends to the unit window integral
with $S$ replaced by $\{w\le J\}\cap E$. Denote this limit by $d_J$.
Another dominated limit gives $d_J\to m/3$ as $J\to\infty$.
Fix finite $J$ with $d_J>0$. Since $\Var N=BJ$, Cauchy--Schwarz
gives $\Var X([0,B))/B\ge (\Cov(X([0,B)),N)/B)^2/J$.
Letting $B\to\infty$ gives $\sigma^2\ge d_J^2/J>0$.
\end{proof}

\section{The variance limit in the finite cylinder}

For fixed dyadic $R$ let $W_{n,R}(x)=\sum_{r\le R}Y_r([x,x+1))$
on $\TT$. The finite process need not be stationary.

\begin{lemma}\label{limit}
For each fixed $R,t$ the pair $(W_{n,R}(x),W_{n,R}(x+t))$
converges in first and second moments, including the mixed moment,
to $(U_{\le R}(0),U_{\le R}(t))$ uniformly in $x$.
\end{lemma}
\begin{proof}
Choose any sequence $x=x(s_0)$, allowing $s_0$ to vary with $n$.
Put $k=\kappa(s_0)$ and change coordinates by
\[
 u=Tk^{1/3}\tau(s_0)\cdot(y-\gamma(s_0)),\qquad
 v=T^2k^{-1/3}\eta(s_0)\cdot(y-\gamma(s_0)).
\]
Keep $z$ unchanged. The absolute Jacobian $T^3$ gives unit intensity.
In every fixed box the new domain eventually has $0\le z\le1$ and
$v\ge f_n(u)$, where the uniform $C^3$ graph expansion gives
\[
 f_n(u)=u^2/2+O(T^{-1}),\qquad f'_n(u)=u+O(T^{-1}).
\]
On bounded parts of this graph the unwrapped coordinate difference
$x(s)-x(s_0)$ is $u+O(T^{-1})$ by Taylor expansion of $\gamma$
and boundedness of the derivative of $\kappa^{1/3}$.

By the displacement estimates in Lemma~\ref{local} with range
$R+|t|+1$, all retained closed caps for the two windows lie in
one fixed box in these coordinates. Enlarge it to include the
limiting caps as well. Restrict a single unit Poisson process there
to each transformed domain and to $E$. The finite lists eventually
agree almost surely since no point lies on the limiting boundary.

For any triple in the common list write its plane as $v=au+b+cz$.
The lower side uses the minimiser of $v-au$ on the transformed base.
The derivatives at $\pm(|a|+1)$ eventually bracket $a$, so the
minimiser has coordinate $u_n$ with $f'_n(u_n)=a$, by convexity.
Thus $u_n\to a$ and the relative centre tends to $a$.
Normalising the original planar gradient gives
\[
 h=\frac{b+\max(c,0)-f_n(u_n)+au_n}
         {\sqrt{T^4 k^{-2/3}+a^2T^2 k^{2/3}}}.
\]
The support curvature is $k+o(1)$, whence $h\to0$ and $\rho^2\to H$.
The opposite side has inward planar normal $-\eta(s_0)+o(1)$ and
cannot have centre in either window.

Conditional on the projected $(u,z)$ coordinates, the three heights
have a density and give $(a,b,c)$ by an almost surely invertible
linear map. Thus no $a$ hits a window endpoint and no $H$ equals
$R^2$, almost surely. Selection eventually agrees for all triples.
Emptiness then uses the same inequality on the common list, since
each selected cap lies entirely in the box. This gives joint almost
sure convergence in the coupling. Lemma~\ref{mom} supplies uniform
fourth moments at fixed $R$, hence uniform integrability of the
products. The sequence of origins was arbitrary, proving uniformity.
\end{proof}

\begin{proposition}\label{poisson}
As $n\to\infty$,
$\E G_n/L\to m$ and $\Var G_n/L\to\sigma^2$.
\end{proposition}
\begin{proof}
Each centre contributes one unit of length for $L>1$, so
$G_{n,R}=\int_{\TT}W_{n,R}(x)\dd x$. Thus $\E G_{n,R}/L\to\E U_{\le R}(0)$
by Lemma~\ref{limit}. Fubini's theorem on the circle gives
\[
 \frac{\Var G_{n,R}}L
 =\int_{-L/2}^{L/2}\frac1L\int_{\TT}
 \Cov(W_{n,R}(x),W_{n,R}(x+t))\dd x\dd t .
\]
Extend the inner average by zero outside $[-L/2,L/2]$. It is bounded
by $C_{D,R}\mathbf1_{\{|t|\le C_D R\}}$ by Lemmas~\ref{local}
and~\ref{mom}. For each $t$, Lemma~\ref{limit} gives convergence
to the integrand in \eqref{cut}. Dominated convergence therefore
gives $\Var G_{n,R}/L\to v_R$.

By \eqref{tail} and the reverse triangle inequality,
\[
 \limsup_{n\to\infty}
 \left|\frac{\|G_n^\circ\|_2}{\sqrt L}-\sqrt{v_R}\right|
 \le C_D R^{-1/2}.
\]
The corresponding error for the normalised mean is at most $C_D/R$.
Now send $R\to\infty$, using \eqref{cut} and $\E U_{\le R}(0)\to m$.
\end{proof}

\section{Normal approximation with a growing width cutoff}

\begin{proposition}\label{normal}
$\dk(G_n^\circ/\sqrt{\Var G_n},\Phi)=O_D(n^{-1/15})$.
\end{proposition}
\begin{proof}
Choose dyadic $R\asymp L^{3/5}$. Write $s=\|G_n^\circ\|_2$,
$s_R=\|G_{n,R}^\circ\|_2$. By Propositions~\ref{pos} and~\ref{poisson}
and the uniform bound \eqref{tail},
\[
 s\asymp\sqrt L,\qquad |s_R-s|\le C\sqrt{L/R},\qquad s_R\asymp\sqrt L.
\]
Partition $\TT$ into $M=\lfloor L/R\rfloor$ equal arcs $I_i$ of
length in $[R,2R]$. Write
\[
 Z_R=G_{n,R}^\circ/s_R=\sum_{i=1}^M\xi_i,\qquad
 \xi_i=s_R^{-1}\sum_{r\le R}Y_r(I_i)^\circ .
\]
Joining arcs within $C_D R$ gives a dependency graph of bounded
degree by Lemma~\ref{local}. Moreover, by Lemma~\ref{long},
\[
 \|\xi_i\|_3\le\|\xi_i\|_4
 \le C s_R^{-1}\sum_{r\le R}\sqrt{R/r}\le C M^{-1/2}.
\]
The sum is centred with variance one. Thus Chen and Shao
\cite[Theorem~2.7]{chen-shao} with $p=3$ and $\theta=C M^{-1/2}$
give $\dk(Z_R,\Phi)\le C_D M\theta^3=O_D(\sqrt{R/L})$.

For $Z=G_n^\circ/s$, \eqref{tail} also gives
\[
 \|Z-Z_R\|_2\le s^{-1}\big(\|(G_n-G_{n,R})^\circ\|_2+|s_R-s|\big)
 \le C R^{-1/2}.
\]
Compare at thresholds $x\pm\epsilon$ for $Z_R$. Bounded normal
density and Chebyshev's inequality give
\[
 \dk(Z,\Phi)\le C\left(\sqrt{R/L}+\epsilon+1/(R\epsilon^2)\right).
\]
Taking $\epsilon=R^{-1/3}$ gives $O(L^{-1/5})=O_D(n^{-1/15})$.
\end{proof}

\section{Passage to a fixed sample size}

\begin{lemma}\label{compare}
For $j=1,2$ we have $|\E F_n^j-\E G_n^j|\le C_D L^j/n$ for large $n$.
\end{lemma}
\begin{proof}
Expand each power using ordered triples with side choices and
factor $6^{-j}$. Partition the $3j$ positions by equality of the
points, with no repeats within triples. Order the $k$ classes by
first appearance. For each partition and choice of sides integrate
over $k$ independent uniform points. Let $p$ be the volume fraction
of the union of the chosen open caps. Both integrands include the
indicator that all chosen points lie outside the union, even for
overlapping or coincident triples.

Assigning distinct labels and requiring the remaining points to
avoid the union gives weight $(n)_k(1-p)^{n-k}$ for $F_n$.
Poisson tuple integration gives $n^ke^{-np}$ for $G_n$. For $q=np$,
$3\le k\le6$ and $n\ge24$,
\[
 \left|(n)_k n^{-k}(1-p)^{n-k}-e^{-q}\right|\le C n^{-1}e^{-q/2}.
\]
Indeed the factorial ratio is $1+O(1/n)$ and both powers
$(1-p)^{n-k},e^{-q}$ are at most $e^{-3q/4}$. For $p\le1/2$
their logarithms differ by $O((q+q^2)/n)$ by Taylor expansion.
Apply the mean value theorem to the exponential and absorb the
polynomial into $Ce^{q/4}$. For $p>1/2$ use $e^{-q/4}\le e^{-n/8}$.

Since $n^ke^{-q/2}=2^k(n/2)^ke^{-(n/2)p}$, summing the integrated
errors gives at most $C n^{-1}\E G_{n/2}^j$. This is $O(L^j/n)$
by \eqref{total} at length $2^{-1/3}L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The covariance integral is absolutely convergent and positive by
Propositions~\ref{abs} and~\ref{pos}. Both means are $O(L)$, hence
Lemma~\ref{compare} gives
\[
 |\Var F_n-\Var G_n|\le|\E F_n^2-\E G_n^2|
 +|\E F_n-\E G_n|(\E F_n+\E G_n)=O(L^2/n).
\]
The equivalents now follow from Proposition~\ref{poisson}.

Use prefixes of lengths $n$ and $N$ of one independent uniform
sequence, with $N$ independent Poisson of mean $n$. Condition on
a value of $N$ in $[n/2,2n]$ and put $k=\max(n,N)$.
Different hulls require an extra point among the vertices of the
larger hull. Every vertex belongs to a triangular facet, so by
exchangeability
\[
 \Prob(F_n\ne G_n\mid N)\le 3|N-n|\E F_k/k\le C|N-n|n^{-2/3}.
\]
Outside this range Chebyshev gives probability $O(1/n)$.
Since $\E|N-n|\le\sqrt n$, the mismatch probability is $O(n^{-1/6})$.

Write $s_F=\sqrt{\Var F_n}$ and $s_G=\sqrt{\Var G_n}$.
At threshold $\E F_n+xs_F$ the standardised Poisson argument is
$ax+b$, where the moment comparisons give
\[
 a=s_F/s_G=1+O(L/n),\qquad b=(\E F_n-\E G_n)/s_G=O(\sqrt L/n).
\]
Boundedness of $\Phi'$ and $y\Phi'(y)$ gives
$\sup_x|\Phi(ax+b)-\Phi(x)|\le C(|b|+|a-1|)$ by varying the shift
and then the scale near one. Thus Proposition~\ref{normal} gives
\[
 \dk(F_n^\circ/s_F,\Phi)
 \le C_D(n^{-1/6}+n^{-1/15}+L/n+\sqrt L/n)=O_D(n^{-1/15}).
\]
\end{proof}

\section{Further questions}

What is the optimal rate in Theorem~\ref{main}? The Kolmogorov
distance is at least of order $L^{-1/2}$. Indeed, Chebyshev's
inequality puts a fixed positive mass on $O(\sqrt L)$ integers,
and a continuous distribution function misses at least half the
largest jump. Our upper bound loses precision when replacing the
wide caps by their mean. Can the lower bound be attained
by analysing the wide caps jointly with the narrower ones?

\section*{Acknowledgments}

\paragraph{Data availability.}
The proofs use no empirical data.

\paragraph{Funding.}
\emph{[Author to specify funding and any funder role or confirm
that no specific funding was received.]}

\paragraph{Competing interests.}
\emph{[Author to declare any competing interests or confirm
that there are none.]}

\bibliographystyle{plain}
\bibliography{refs}

@article{barany-reitzner,
  author = {B{\'a}r{\'a}ny, Imre and Reitzner, Matthias},
  title = {On the variance of random polytopes},
  journal = {Advances in Mathematics},
  volume = {225},
  pages = {1986--2001},
  year = {2010},
  doi = {10.1016/j.aim.2010.04.012}
}

@misc{besau,
  author = {Besau, Florian and Gusakova, Anna and Th{\"a}le, Christoph},
  title = {Random polytopes in convex bodies: {Bridging} the gap between extremal containers},
  year = {2024},
  archivePrefix = {arXiv},
  eprint = {2411.19163},
  howpublished = {\href{https://arxiv.org/abs/2411.19163}{arXiv:2411.19163}}
}

@article{calka-yukich,
  author = {Calka, Pierre and Yukich, J. E.},
  title = {Variance asymptotics for random polytopes in smooth convex bodies},
  journal = {Probability Theory and Related Fields},
  volume = {158},
  pages = {435--463},
  year = {2014},
  doi = {10.1007/s00440-013-0484-1}
}

@article{chen-shao,
  author = {Chen, Louis H. Y. and Shao, Qi-Man},
  title = {Normal approximation under local dependence},
  journal = {The Annals of Probability},
  volume = {32},
  number = {3A},
  pages = {1985--2028},
  year = {2004},
  doi = {10.1214/009117904000000450}
}

@article{dwyer,
  author = {Dwyer, Rex A.},
  title = {Random convex hulls in a product of balls},
  journal = {Probability Theory and Related Fields},
  volume = {86},
  pages = {457--467},
  year = {1990},
  doi = {10.1007/BF01198169}
}

@misc{thale,
  author = {Th{\"a}le, Christoph},
  title = {Uniform {Berry}--{Esseen} bounds for random polygons},
  year = {2026},
  archivePrefix = {arXiv},
  eprint = {2612.00369},
  howpublished = {\href{https://arxiv.org/abs/2612.00369}{arXiv:2612.00369}}
}
\end{document}